\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads

\kiwititle{Large holes in even dimensions}{Valtr's large-hole conjecture in even dimensions}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
Fix $d$ even, $d\ge4$, and integers $k\ge0$ and $n\ge1$. Suppose that every simplex spanned by $d+1$ points of a finite set in general position in $\mathbb R^d$ contains at most $k$ further points. If the set is sufficiently large, it contains $n$ points in convex position whose convex hull contains no other point of the set. Together with Valtr's planar and odd-dimensional results, this proves his conjecture in all dimensions.
\end{abstract}
\maketitle

\section{Introduction}

A bound on the number of points inside each simplex gives local
control of a point set. Valtr~\cite{Valtr} conjectured that it forces a
global conclusion, the existence of arbitrarily many points in convex
position enclosing no others, once the original set is large enough.
He proved this in the plane and in every odd dimension. We settle the
remaining cases. The local hypothesis matters. Without it, arbitrarily
large sets in general position can have bounded hole size, as shown
by Horton~\cite{Horton} in the plane and Valtr~\cite{Valtr92} in higher
dimensions. See also~\cite[Theorem 8 and discussion]{BK}.

\begin{theorem} Let $d=2m\ge4$ and let $k\ge0$ and $n\ge1$ be integers. Every sufficiently large finite set $P\subset\mathbb R^d$ in general position such that each simplex on $d+1$ points of $P$ contains at most $k$ further points of $P$ contains an $n$-hole. That is, there are $n$ points in convex position whose convex hull contains no further point of $P$.
\end{theorem}

All counts of points in a simplex refer to the ambient set $P$. General position means that every at most $d+1$ points are affinely independent. In particular no point of $P$ other than the vertices belongs to a proper face of a simplex on $P$.

In Valtr's terms the hypothesis says that $P$ is $k$-convex (no simplex determined by $d+1$ points of $P$ has more than $k$ points of $P$ in its interior), and an $n$-hole is a set of $n$ points of $P$ in convex position whose convex hull contains no other point of $P$. The theorem is therefore exactly the case $d$ even, $d\ge4$, of the statement Valtr conjectures for all $d\ge2$; together with his Theorems 2 and 3 it gives the conjecture in every dimension. No bound on the required size of $P$ is claimed.

We follow Valtr in using Ramsey's theorem to make the interior counts
uniform before comparing two triangulations. For odd $d$, the counts
of simplices differ for two triangulations of a cyclic polytope on
$d+2$ points~\cite[Lemma 5]{Valtr}. In even dimension all triangulations
of a cyclic polytope have the same number of top-dimensional simplices.
Valtr points out this obstruction at the end of Section~3 of~\cite{Valtr}.
See also the discussion after Theorem~15 of~\cite{BK}, which credits
Rambau~\cite{Rambau} (Corollary~1.2(i) of the preprint). We keep track of the identities of
the interior points in those simplices. Two triangulations together
show that the even positions in a tuple determine its interior
points. We then separate these points from part of the original
sequence and run a second count.

\section{Cyclic sequences}

Call an ordered sequence cyclic if the affine orientation of every increasing $(d+1)$-tuple has the same nonzero sign. Every sufficiently long sequence in general position contains an arbitrarily long prescribed cyclic subsequence by finite Ramsey~\cite[Theorem 15]{BK}.
For a cyclic sequence of length $s\ge d+1$ we recall Gale's evenness
criterion~\cite{Gale} and the pulling triangulations at the first and last vertices.

The hyperplane through any $d$ sequence elements has all remaining points in the same gap of the ordered indices on the same side, with the sign alternating across the chosen indices. Indeed, moving the test point into its sorted position in the determinant gives this rule. Consequently the facets avoiding the first element are exactly the unions of $m$ disjoint consecutive pairs among indices $2,\ldots,s$. To see this, every run of chosen indices between unchosen ones must have even length. The final run is even too since $d$ is even and the first index was unchosen. Conversely, such pairs give a supporting hyperplane. This observation also gives convex position, since each element belongs to a supporting facet obtained from $m$ disjoint consecutive pairs, allowing the first index as well.

Coning the facets avoiding the first element to that element triangulates the convex hull. Its simplices have the first element followed by $m$ disjoint consecutive pairs. The reversed construction has $m$ disjoint consecutive pairs followed by the last element. Each has
\[
 T(s)=\binom{s-m-1}{m}
\]
simplices, by counting their pair starts with successive starts at least two apart. Distinct simplex interiors in a triangulation are disjoint, and the boundaries add no further points of $P$. In particular the entire hull contains at most $kT(s)$ points of $P$ other than the sequence elements.

\section{The even positions determine each interior point}

Fix a total order on $P$. For an increasing $(2m+1)$-tuple $I$ in a sequence write $f_a(I)$ for the $a$th point of $P$ in the interior of its simplex whenever present. By repeated finite Ramsey we may take an arbitrarily long prescribed cyclic sequence $X=(x_1,\ldots,x_s)$ in $P$ with these properties.

\begin{enumerate}
\item Every such simplex has the same number $c\le k$ of interior points.
\item For each $1\le a\le c$, equality $f_a(I)=f_a(J)$ depends only on the relative order and overlaps of the two tuples.
\item If $c>0$, the sign of the orientation of any $d$ sequence elements
in increasing order followed by $f_1(I)$ depends only on the joint order
pattern of their indices and $I$.
\end{enumerate}

For the last two properties color subsets of each size at most $2(2m+1)$ by the finite table of all such equalities and orientations on the subset. All required lengths below are fixed before the original size of $P$ is chosen. If $c=0$, a triangulation already gives the desired hole by taking $n$ sequence elements, increasing $n$ to at least $d+1$ if necessary.

Fix $a$. Let $D$ consist of positions where changing that one entry of a tuple changes $f_a$. Property 2 makes this independent of the particular change. The value depends only on entries in $D$, since two tuples agreeing there are connected by valid single-entry changes elsewhere. For example, move first to their componentwise minimum from left to right, then to the second tuple from right to left.

We claim $|D|\le m$. If $f_a(I)=f_a(J)$, then every index of $I$ at a position in $D$ must occur somewhere in $J$. Otherwise realize the same joint order pattern twice with $J$ fixed and just this unshared index of $I$ changed, possible for $s\ge 2(2m+1)+1$. Property 2 would give the same value after changing an entry in $D$. Now vary each tuple position independently in its own successive block of $\lfloor s/(2m+1)\rfloor$ indices. Distinct choices at positions in $D$ yield distinct values by the preceding observation. All these points are nonvertices in the hull of $X$. Since the hull has at most $kT(s)$ such points, $|D|\ge m+1$ is impossible for sufficiently large $s$.

On the other hand $D$ meets each of the pairs of positions $(2,3),(4,5),\ldots,(2m,2m+1)$. Otherwise take two simplices of the first triangulation agreeing except for that pair, leaving room to replace $(i,i+1)$ by $(i+2,i+3)$ without moving the other pairs. They would have an interior point in common. The last triangulation similarly forces $D$ to meet $(1,2),(3,4),\ldots,(2m-1,2m)$. Thus $D$ is a vertex cover of the path on $2m+1$ positions of size at most $m$. The unique such cover is
\[
 D=\{2,4,\ldots,2m\},
\]
since the complement is an independent set of size at least $m+1$. This holds for every label $a$.

\section{Separation and a second count}

Assume $c\ge1$. Choose $m$ successive large disjoint blocks of indices in $X$, with one fixed index before the first block, between each two blocks, and after the last block. For a transversal of the blocks put its $m$ elements in the even positions of a tuple $I$ and the $m+1$ fixed elements in the odd positions. Consider $f_1(I)$.

Choose a hyperplane through $d$ elements of $X$, exactly one between the first two blocks and all the others before the first block. Leave enough indices for these choices. The first two blocks lie in opposite open half-spaces. No point $f_1(I)$ lies on the hyperplane by general position and convex position of $X$. Take the hyperplane indices distinct from the fixed odd indices. Their
joint order with the tuple is constant, so property~3 places all the
$f_1(I)$ on the same side.

Choose one of the first two blocks on the opposite side to these interior points. Vary only the even entry in that block, fixing every other entry of $I$. Leave the first and last indices of the varying block unused as spare indices. Denote the resulting values by $y_i$, where $i$ is the varying index. They are distinct since that position belongs to $D$ for label 1. There is a fixed set $F$ of $2m$ elements of $X$ such that
\[
 y_i\in\operatorname{conv}(F\cup\{x_i\}).
\]
All $y_i$ lie strictly across the separating hyperplane from the varying block.

Choose by Ramsey a long subsequence $Y=(y_i:i\in B)$ of length $t$ that is cyclic and for which every simplex has the same number $c'$ of interior points of $P$. We can prescribe $t$ first, then make the original blocks sufficiently large. If $c'=0$ we are done. Otherwise the triangulation count gives at least $T(t)$ points in $P\cap\operatorname{conv}Y$.

Now $\operatorname{conv}Y$ lies in the hull of $F\cup\{x_i:i\in B\}$ and is disjoint from $\operatorname{conv}\{x_i:i\in B\}$. No element of $X$ can belong to $\operatorname{conv}Y$ since it is extreme in $\operatorname{conv}X$ and all $y_i$ are nonvertices there. Thus each point counted lies inside a simplex on $F\cup\{x_i:i\in B\}$, by triangulation and general position. It equals some $f_a(I)$ for such a simplex.

At least one even position of $I$ must come from $F$. Otherwise all $m$ even entries are from the varying block. No fixed entry can occur between them, as $F$ is outside that entire block. Only the two outside odd positions may need replacement. Replace both outside odd positions by the two spare indices of the varying block. The point $f_a(I)$ remains unchanged and is inside the hull of the varying block, a contradiction.

There are at most $k$ labels, each determined on the tuple by its even entries. The unordered set of even entries determines their increasing order. Choosing one required member of $F$ and then the remaining even entries gives
\[
 |P\cap\operatorname{conv}Y|
 \le k(2m)\binom{t+2m}{m-1}.
\]
This is smaller than $T(t)$ for sufficiently large $t$, proving the theorem. $\square$

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean proof of Theorem~1.1 is \texttt{KiwiLean.R052.}\allowbreak\texttt{valtr\_even}.
The result \texttt{large\_holes} covers every dimension at least three.
Both proofs count deletions. The triangulation argument in Sections~2--4
is not formalized. The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/discrete-geometry-and-tilings/r052-large-holes-in-even-dimensions/lean-extension.md}{additional results} \texttt{valtr\_nongeneric}
and \texttt{valtr\_bounded\_unions} remove the general-position hypothesis
and allow a fixed number of classes with the simplex bound imposed
within each class, in every dimension. This extends the conclusion
of~\cite[Theorem 6]{Valtr} beyond the planar and odd-dimensional cases.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/discrete-geometry-and-tilings/r052-large-holes-in-even-dimensions/lean-proof.md}{formalization notes}
in the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/discrete-geometry-and-tilings/r052-large-holes-in-even-dimensions/PROOF.md}{archived version}~\cite{Archive}
describe the formal results. The accompanying package contains 16 Lean source files.

\kiwideclarations{Archive}{the large-hole theorem}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}